\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=154mm,textheight=235mm,centering,headsep=7mm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\den}{\operatorname{den}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\HH}{\mathcal H}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ee}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\qrev}{Q^{\rev}}
\newcommand{\gammak}{\frac{(\log k)^3}{(\log\log k)^2}}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={Small denominators of parity observations on rational Collatz cycles},
pdfauthor={MoZiling8},pdfsubject={Research preprint},pdflang={en}}
\title[Small denominators of parity observations]{Small denominators of parity observations\\ on rational Collatz cycles}
\DeclareRobustCommand{\penname}{MoZiling8}
\author{\penname}
\date{December 29, 2026. Research preprint}
\begin{document}
\begin{abstract}
For a positive rational Collatz cycle, consider its total and the sums
selected by all shifts of its parity word. At every admissible weight,
the binary logarithm of the reduced denominator of the total, divided
by the shortcut period $n$, tends to one in probability, uniformly
in the weight.
A local product bound gives a finite estimate even at sparse weights.
Reversal and a bound on the least state yield a deterministic test
for complete failure of detection in $2^{n/2+o(n)}$ bit operations
and polynomial space. We then fix a family of paired words of length
$4h$ with $k$ sign changes per half-period. Almost every word at
each run count has observation denominator $4^{h-o(h)}$. Yet moving
one change of sign by one place can increase its base-four logarithm
from polylogarithmic in $h$ to $h-o(h)$, with $h$ and $k$ unchanged.
\end{abstract}
\maketitle

\section{Introduction}

On positive rationals with odd denominator in lowest terms, let $T$
send $x$ to $(3x+1)/2$ when its numerator is odd and to $x/2$
otherwise. Write $(z_i)$ for a cycle, $s_i$ for its parity bits and
$n$ for the number of steps under consideration. A word is primitive
if its least cyclic period is its length. Unless indicated otherwise,
a sum over positions is over one lap, with indices taken modulo $n$.
Index ranges such as $j<n$ start at zero.

All states have the same reduced denominator $Q$. Let
\begin{equation}\label{eq:obs}
 R=\sum_{i<n}z_i,\quad R_j=\sum_{i<n}s_{i+j}z_i,\quad
 Q_0=\den R,\quad Q_1=\lcm(Q_0,\den R_0,\ldots,\den R_{n-1}).
\end{equation}
Here $\den$ takes the positive reduced denominator. Thus $Q_0\mid
Q_1\mid Q$. The single-tag problem \cite{FC} asks whether a primitive
word with $Q>1$ must have $Q_1>1$. We study how numerous and how
stable exceptions to large denominator bounds can be. The question
of whether even one primitive word has $Q>1$ and $Q_1=1$ remains open
in this paper.

\subsection*{Three results}
Let $K$ be the number of ones and put $D=2^n-3^K$. Admissibility
means $K\ge1$ and $D>0$. We use natural logarithms unless the base
is indicated. Uniformly in $K$ at length $n$, one has
$\log_2D=n-O(\log n)$ by the standard lower bound for a linear form
in $\log 2$ and $\log 3$ recalled below.

\begin{theorem}[Counts at every weight]\label{th:typical}
Fix $0<\ee\le1$. Among the primitive words of length $n$ and any
admissible weight $K$, the proportion with $Q_0\le D^{1-\ee}$
is $O_\ee(1/n)$ uniformly in $K$. It decays faster than any
inverse power of $n$ if $\min(K,n-K)\to\infty$, and exponentially
if $\min(K,n-K)\ge c n$ for fixed $c>0$. All three bounds hold
with $Q_1$ in place of $Q_0$ and for rotation classes.
\end{theorem}

The finite estimate in Theorem~\ref{th:finite} also applies to all
labelled words, including proper powers. The proof fixes the letters
outside a short interval. It bounds the number of exceptional fillings
without first listing the divisors of $D$.

\begin{theorem}[A search over smaller denominators]\label{th:algorithm}
At length $n$ the number of primitive rotation classes with $Q_0=1$,
summed over the admissible weights, is at most $2^{n/2+o(n)}$.
One can list all such classes and test $Q>1$, $Q_1=1$ on them in
$2^{n/2+o(n)}$ deterministic bit operations and polynomial working space.
\end{theorem}

A complementary example uses signs $e_i\in\{1,-1\}$ with
$e_{i+h}=-e_i$. Encode $+1$ by $01$ and $-1$ by $10$ over $2h$
signs, so $n=4h$. A change is a position $j$ with $e_j\ne e_{j-1}$.
There are $k$ changes modulo $h$, where $k$ is odd. Put
$A=4^h+3^h$. In this family $Q_0=Q_1$, denoted by $L$, and $L\mid A$.
Theorem~\ref{th:finite} gives the conclusions of
Theorem~\ref{th:typical} with $(n,K,D,Q_0)$ replaced by
$(h,k,A,L)$ for odd $1\le k<h$. The next theorem describes how
far individual words can depart from this behavior.

\begin{theorem}[One displaced change]\label{th:move}
Fix $0<\delta<1$. There are primitive paired words with $h,k\to\infty$,
$k/h\to\delta$, and
\begin{equation}\label{eq:asymp}
 \log_4 L\sim\frac12\gammak .
\end{equation}
Moving one change forward by one position modulo $h$ gives another
primitive paired word with the same $h,k$ and
$\log_4 L'=(1-o(1))h$. Both denominators exceed one.

More generally, for every function $\kappa(h)\to\infty$ one can choose
a sequence of such pairs with $k\to\infty$, $k\le\kappa(h)$,
\begin{equation}\label{eq:slow}
 \frac{\log_4 L}{h}\sim\frac{\delta}{2k}\gammak ,
 \qquad \frac{\log_4 L'}{h}\to1 .
\end{equation}
In this second assertion $\delta$ is the density before stretching.
\end{theorem}

The move reverses one sign in each half and changes exactly four
binary positions. In particular, no growing upper allowance on $k$
can by itself imply a uniform bound $L\ge4^{ch}$ with $c>0$.
Even $L\ge4^{ch/k^{1-\beta}}$ fails for any fixed $c>0$ and
$0<\beta<1$. These examples concern the size of the denominator.
They do not refute the single-tag test.

\subsection*{Relation to earlier work}
Lagarias \cite[Theorems 4.1 and 4.3]{Lag} used short-block recovery
and estimates for numerator congruences in the study of rational
cycles. Related work includes the ordinary-clock denominator laws
in \cite{CM}, the deletion estimate of Sharma
\cite[Theorem 5.3]{Sharma} and the distribution of cancellation at
fixed weight studied by Hong \cite{Hong}. Those results concern the
denominator of a cycle or its cancellation factor. The denominator
of the total depends on two such factors evaluated on the same word
in opposite directions.

There is overlap in the conclusions. At densities bounded away from
zero and one, a vanishing exceptional proportion follows from
\cite[Theorem 1]{Hong} and reversal. In the range
$1/2\le K/n<\log_3 2$, \cite[Lemma 9]{Hong} gives a particularly
strong tail estimate. We make the deduction explicit in
Section~\ref{sec:search}. Our local estimate is uniform down to
bounded weights, works without a divisor-count loss, and also
treats change positions in the paired model. The search theorem
specifies the cost of producing and checking candidates. Its
count exponent can also be recovered by adapting the deletion
argument, as explained below.

The use of a cycle minimum for enumeration has a classical precedent
in Belaga's work on $3x+d$ cycles \cite{Bel}. We combine that bound
with the constraint on the two directions imposed by the total.
The reversal identities used here occur in \cite{First,Prime}.
The paired formulas and a fixed-run lower bound occur in
\cite{Run}. In particular the latter gives, for fixed odd $k$ and
sufficiently large $h$, $kL>4^{\lceil h/(k(k-1)+1)\rceil}$.
We include proofs of the identities to fix all normalizations.
Theorem~\ref{th:move} uses different periods in different columns
to make the exponent small, then recovers a nearly full exponent
by a single change of position.

\section{The two orientations}\label{sec:two}

\subsection{General words}
For a binary word $s$ of length $n$ and weight $K$, define
\[
 F_i=\sum_{j=0}^{n-1}s_{i+j}2^j3^{\sum_{j<u<n}s_{i+u}},\qquad
 P_j=\sum_{i<j}s_i,\qquad u_j=3^{P_j}2^{-j},\qquad v_j=1/u_j .
\]
Iteration gives $z_i=F_i/D$. Indeed,
$2F_{i+1}=3^{s_i}F_i+Ds_i$, and $F_i\bmod 2=s_i$.
Since $D$ is coprime to $6$, the reduced denominator
$Q=D/\gcd(D,F_0)$ is independent of $i$. The least period of the
states equals that of the word, by uniqueness of the periodic solution
for prescribed bits and by recovery of parity.

Write $F^*$ for the initial numerator of the reversed word
$s_{n-1}\cdots s_0$ and $\qrev$ for its denominator.
In congruences and gcds with an integer modulus we interpret
rationals with invertible denominators by reduction modulo that modulus.

\begin{lemma}\label{le:rev}
With $U=\sum_{j<n}u_j$ and $V=\sum_{j<n}v_j$, one has
\begin{equation}\label{eq:rev}
 Q_0=\frac{D}{\gcd(D,UV)}
     =\frac{D}{\gcd(D,F_0F^*)}
     =\frac{Q\qrev}{\gcd(D,Q\qrev)} .
\end{equation}
\end{lemma}
\begin{proof}
Modulo $D$ we have $u_n=v_n=1$ and $F_i=u_iF_0$.
Summing $2u_{i+1}=(1+2s_i)u_i$ and
$v_{i+1}-v_i=(1-4s_i/3)v_i$ gives
\[
  2^n U\equiv 4 F^*,\qquad 3^K V\equiv 4 F_0\pmod D,
\]
since $F^*=2^{n-1}\sum s_i u_i$ and
$F_0=3^{K-1}\sum s_i v_i$. Now sum the $F_i$ and use that
$2,3$ are units. For $p^a\parallel D$, the exponent of $p$ in
the middle quotient is $\max(0,v_p(Q)+v_p(\qrev)-a)$, as in the
last one.
\end{proof}

For repeated words the sums in \eqref{eq:obs} are always taken
over the entire stated length. Changing the number of laps can
change their denominators.

\subsection{Paired words}
Put $r=3/4$, $E(X)=\sum_{j<h}e_jX^j$ and
$J=\{0\le j<h:e_j\ne e_{j-1}\}$. List $J$ as
$p_0<\cdots<p_{k-1}$ and set
$M(X)=\sum_{i<k}(-1)^i X^{p_i}$. Each odd-cardinality subset
$J$ determines the signs up to global negation, which is a rotation
by $h$ signs. The marked set is primitive modulo $h$ exactly when
the sign period is $2h$. In fact any proper repetition count of the
marks divides $k$ and is odd. Each repeated piece then has odd weight
and reverses signs. Conversely, a period of the signs fixes the marks,
and $h$ itself is not a sign period. A shorter even period of the
encoded word would give a shorter sign period. An odd period would
force all adjacent bits to be complementary and the signs constant.
This also shows that a rotation between two such encodings must
have even displacement.

\begin{lemma}\label{le:pair}
For the paired words,
\begin{align}
 Q&=\frac{A}{\gcd(A,E(r^{-1}))}>1,\qquad
 \qrev=\frac{A}{\gcd(A,E(r))},\label{eq:e}\\
 L=Q_0=Q_1&=\frac{A}{\gcd(A,E(r)E(r^{-1}))}
 =\frac{A}{\gcd(A,M(r)M(r^{-1}))}
 =\frac{Q\qrev}{\gcd(A,Q\qrev)} .\label{eq:m}
\end{align}
\end{lemma}
\begin{proof}
Let $b_i=(1+e_i)/2$, so the two bits are $(1-b_i,b_i)$.
Writing $x_i=2z_{2i}-3$ gives
\begin{equation}\label{eq:x}
 4x_{i+1}=3x_i+e_i,\qquad x_{i+h}=-x_i,\qquad
 x_0=-3^{h-1}E(r^{-1})/A .
\end{equation}
The sign change follows by uniqueness. The last numerator is odd
and has absolute value at most $4^h-3^h<A$. Thus $|x_i|<1$, and
$x_i$ and $z_{2i}$ have the same odd denominator. Reversing the binary
word reverses the order of the signs and changes all their signs,
giving \eqref{eq:e}.

Work modulo $Q$. Multiply the states by $Q$ and normalize by the
unit $Qz_0$. In block $i$ the two resulting weights are $r^i$ and
$(3/2-b_i)r^i$. As $r^h=-1$, the total normalized weight is
$-C$, where $C=\sum_{i<2h}b_i r^i=E(r)$ modulo $Q$.
Each shifted bit is $b_{i+j}$ or its complement for a fixed offset
depending on the position in the block. The resulting sums are
multiples of $C$ since the constant weight sums to zero,
$\sum b_{i+j}r^i=r^{-j}C$, and pairing the two halves gives
\[
 2\sum_{i<2h} b_i b_{i+j}r^i=(1+r^{-j})C\pmod Q .
\]
Hence $Q_0=Q_1=Q/\gcd(Q,C)$. Finally
$(1-X)E(X)\equiv\pm2M(X)\pmod{X^h+1}$ and $1-r,1-r^{-1}$
are units modulo $A$. Comparing prime exponents gives \eqref{eq:m}.
\end{proof}

\section{Uniform counts by local replacement}\label{sec:counts}

We give a common argument for two finite spaces. The sample is a
uniform $b$-subset of the $N$ labelled positions on a circle.
The first row uses the positions of ones, the second the positions of
changes. Write $H$ for the modulus and $W$ for the denominator
being bounded.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Positions & $(N,b)$ & $H$ & $W$ & $x$ & $y$\\
\midrule
Ones & $(n,K)$ & $D$ & $Q_0$ & $U$ & $V$\\
Changes & $(h,k)$ & $A$ & $L$ & $M(r)$ & $M(r^{-1})$\\
\bottomrule
\end{tabular}
\end{center}
Here $1\le b<N$, and the other restrictions in Section~\ref{sec:two}
apply. In either row $W=H/\gcd(H,xy)$. For nonzero
$z\in\Z[1/6]$ let $[z]$ be the positive integer left on removing
all powers of 2 and 3 from $|z|$.

\begin{lemma}[Two evaluations]\label{le:two}
Let $H$ be a positive integer coprime to $6$, and let $(x_i,y_i)_{1\le i\le t}$
be pairs in $\Z[1/6]^2$ with distinct first coordinates and
distinct second coordinates. If $W_i=H/\gcd(H,x_i y_i)$,
then for $t\ge2$
\begin{equation}\label{eq:cost}
 H^{t-2}\ \bigm|\ \prod_i W_i
       \prod_{i<j}[x_i-x_j][y_i-y_j] .
\end{equation}
\end{lemma}
\begin{proof}
For each $p^a\parallel H$, choose indices $u,v$ maximizing
$v_p(x_u)$ and $v_p(y_v)$, respectively, allowing $v_p(0)=+\infty$.
The loss $\sum_i v_p(H/W_i)$ at those indices is at most $2a$,
including when $u=v$. At each other index the loss is bounded by
\[
 v_p(x_i)+v_p(y_i)
 \le v_p(x_i-x_u)+v_p(y_i-y_v).
\]
Each difference in a given coordinate is charged at most once.
The indices may depend on $p$. Summing and subtracting from $ta$
gives \eqref{eq:cost}.
\end{proof}

\begin{lemma}[A window of length $w$]\label{le:window}
Suppose $t\ge2$ distinct subsets agree off a cyclic interval of
$w$ positions and have the same cardinality. Then
\begin{equation}\label{eq:local}
 \prod_{i=1}^t W_i > H^{t-2}\,2^{-6w\binom t2}.
\end{equation}
\end{lemma}
\begin{proof}
Rotate all subsets to start the interval at zero. The denominators
are unchanged. For ordinary words the two prefix counts first differ
by one in absolute value, and the same holds at their last difference.
In $U_i-U_j$ the last differing index $b'$ contributes a term with
2-adic valuation $1-b'$. All earlier differences have larger
valuation because all powers of 3 are odd. For $V_i-V_j$ use the first differing index
$a'$ and valuation $1+a'$. Thus neither difference vanishes.

The terms with index at least $w$ cancel. Multiplying the first
$w$ terms of $U$ by $2^{w-1}$ gives a positive integer at most
$\sum_{i<w}3^i2^{w-1-i}=3^w-2^w$. For $V$ replace index zero
by $w$, which does not change a difference. If the window weight
is $J_0$ and its reversed prefix counts are $\widehat P_j$, then
\[
 \sum_{i=1}^{w}2^i3^{-P_i}
 =2^w3^{-J_0}\sum_{j=0}^{w-1}2^{-j}3^{\widehat P_j}.
\]
Both stripped differences are therefore less than $3^w$.

For change positions the coefficients of $M$ outside the window
are fixed, since the number of changes inside it is fixed. A difference
is a nonzero integer polynomial of degree at most $w-1$ with
coefficients of absolute value at most 2. After removing a monomial,
the rational root test excludes both $3/4$ and $4/3$. Clearing with
$4^{w-1}$ or $3^{w-1}$ bounds each stripped value by
$2(4^w-3^w)$. The product of the two bounds for either model is
strictly less than $2^{6w}$. Apply Lemma~\ref{le:two}.
\end{proof}

\begin{theorem}[Finite layer estimate]\label{th:finite}
For $0<\ee\le1$, set
\[
 t=\lceil4/\ee\rceil,\qquad B=\lceil64t/\ee\rceil,\qquad
 \ell=\lfloor N/B\rfloor,\qquad
 u=\lceil b\ell/N\rceil,\quad v=\lceil(N-b)\ell/N\rceil .
\]
If $N\ge B$ and $\log_2 H\ge N/2$, then
\begin{equation}\label{eq:layer}
 \Pr\{W\le H^{1-\ee}\}\le
 \min\left(1,\frac{B(t-1)}{\binom{u+v}{u}}\right).
\end{equation}
\end{theorem}
\begin{proof}
For $w\le 2\lceil N/B\rceil$ the outside of any fixed window admits
at most $t-1$ exceptional fillings. Otherwise \eqref{eq:local} gives
\[
 \frac{t\ee N}{4}
 \le (t\ee-2)\log_2 H
 <6w\binom t2
 \le \frac{12Nt(t-1)}{B}<\frac{t\ee N}{4}.
\]
Partition the circle in advance into $B$ intervals of lengths
$\ell$ and $\ell+1$. Some interval has density at least $b/N$ and
the next has density at most $b/N$. This follows by crossing the
average in cyclic order and also holds when all densities agree.
The union of the two intervals contains at least $u$ selected and
$v$ unselected positions.

For each of the $B$ possible unions fix the outside. If the inside
has $j$ selected positions and meets both thresholds, the group
has $\binom wj\ge\binom{u+v}{u}$ members, at most $t-1$ of them
exceptional. Sum over disjoint outside choices for this union
and then over the $B$ unions. Every exception has been counted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:typical} and its paired version]
In the first model the rational case of the logarithmic form
estimate of Matveev \cite{Mat,Eve} gives an absolute $C$ with
\begin{equation}\label{eq:mat}
 D/2^n=|1-2^{-n}3^K|\ge (en)^{-C}.
\end{equation}
The bases are fixed, the product differs from one, and the maximum
absolute exponent is $n$. This verifies the size condition uniformly
for large $n$. In the second model $A>4^h$.

By symmetry put $m=\min(b,N-b)$ in the role of $b$ in the
binomial coefficient. Then $u\ge1$ and $v\ge N/(4B)$, proving
the first rate. For $m\ge2B$,
\[
 \frac{m}{2B}\le u\le\frac{2m}{B},\qquad
 v\ge\frac{N-m}{2B},\qquad
 \binom{u+v}{u}\ge (1+v/u)^u\ge (N/m)^{m/(8B)} .
\]
The last inequality uses $(3+x)/4\ge x^{1/4}$ for $x=N/m$.
For $m\to\infty$, the logarithm of the last bound divided by
$\log N$ tends to infinity, as seen by splitting at $m=\sqrt N$.
It is at least a positive multiple of $N$ before division when
$m\ge cN$.

A repetition count $a\ge2$ divides $N,b$ and accounts for at most
$\binom{N/a}{b/a}\le\binom Nb^{1/a}$ subsets, by allowing the
$a$ pieces to vary independently. For $m\ge3$ the nonprimitive
fraction is at most $N/\sqrt{\binom N3}=o(1)$. For $m=2$ it is
at most $1/(N-1)$ and for $m=1$ it is zero.
Each primitive subset class has the same size $N$, and
Lemma~\ref{le:pair} and the preceding correspondence apply to
the paired model. Finally $Q_0\mid Q_1$.
\end{proof}

\section{Counting and enumerating the exceptions}\label{sec:search}

\subsection{The least state}
For a positive integer $m$, write $\tau(m)$ for its number of
positive divisors. Fix an admissible $(n,K)$ and a threshold
$1\le T_0\le D$. Denote by $C(n,K,T_0)$ the number of primitive
rotation classes with $Q_0\le T_0$. A class and the class of its
reversal may be distinct.

\begin{proposition}\label{pr:least}
Put
\[
 U_q=\left\lfloor\frac{qK(2^n+3^K)}{6D}\right\rfloor .
\]
Then
\begin{equation}\label{eq:least}
 C(n,K,T_0)\le
 2\sum_{\substack{q\mid D\\q^2\le DT_0}}\lceil U_q/2\rceil
 \le\tau(D)\left(1+\frac{K(2^n+3^K)}6\sqrt{\frac{T_0}{D}}\right).
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{eq:rev}, $Q\qrev\le DT_0$. In the orientation with the
smaller denominator $q$ write the states as $a_i/q$. Each $a_i$
is coprime to $q$. The rule on numerators is
\begin{equation}\label{eq:step}
 a_{i+1}=
 \begin{cases}
 a_i/2&\text{if $a_i$ is even},\\
 (3a_i+q)/2&\text{if $a_i$ is odd}.
 \end{cases}
\end{equation}
The minimum $a$ occurs once by primitivity and determinism. It is
odd because an even minimum would be followed by a smaller term.
Multiplying successive state ratios gives
\[
 \log(2^n/3^K)=\sum_{i:s_i=1}\log(1+q/(3a_i))
 \le Kq/(3a).
\]
Here the parity bits refer to the chosen orientation. Since
$\log x\ge2(x-1)/(x+1)$ for $x\ge1$, this gives $a\le U_q$.
Every pair $(q,a)$ determines at most one oriented class, and
reversal accounts for the factor two. Use
$2\lceil U_q/2\rceil\le U_q+1$ to obtain the second bound.
\end{proof}

\subsection*{A tighter cutoff}
The same product gives Belaga's bound at fixed length
\cite[eq.~(3.6)]{Bel}. Indeed $2^n\le(3+q/a)^K$, so
\begin{equation}\label{eq:tight}
 a\le V_q=\left\lfloor\frac{q}{2^{n/K}-3}\right\rfloor
   =\max\{m\in\Z_{\ge0}:2^n m^K\le(3m+q)^K\}\le U_q .
\end{equation}
For the last inequality put $a_*=q/(2^{n/K}-3)$. Then
$\log(2^n/3^K)=K\log(1+q/(3a_*))\le Kq/(3a_*)$,
so the same lower estimate for the logarithm gives the claim.
Thus $U_q$ may be replaced by $V_q$ in the first sum of
\eqref{eq:least}. Binary search on $[0,U_q]$ uses integers
of $O(n^2)$ bits and takes polynomial time per divisor.

For every fixed $0<\ee\le1$, \eqref{eq:mat} and \eqref{eq:least}
give
\begin{equation}\label{eq:global}
 \sum_{K:\,3^K<2^n,\ K\ge1} C(n,K,D^{1-\ee})
 \le 2^{(1-\ee/2)n+o(n)} .
\end{equation}
Indeed $\tau(m)=m^{o(1)}$. For each fixed $\eta>0$, the inequality
$j+1\le p^{\eta j}$ holds at all primes $p\ge 2^{1/\eta}$. The
remaining finitely many primes each contribute a bounded factor to
$\tau(m)/m^\eta$. This proves the asserted uniform divisor estimate
as $D\to\infty$.

\begin{proof}[Proof of Theorem~\ref{th:algorithm}]
For each admissible $K$ perform the following steps.
\begin{enumerate}
\item Test every integer $1\le q\le\lfloor\sqrt D\rfloor$ for
divisibility into $D$. Include $q=1$ even when the final test
requires $Q>1$.
\item For each divisor, try the odd $a\le U_q$ coprime to $q$.
Run \eqref{eq:step} for $n$ steps. Require all intermediate
values to exceed $a$, the last value to equal $a$, exactly $K$
odd inputs, and the sum of the $n$ input numerators to be a
multiple of $q$.
\item Recover the word and its reversal. Compute both reduced
denominators. Retain only the orientation with smaller denominator
as a generator, breaking ties by the lexicographically smaller
least rotation. Emit both distinct rotation classes, or one in
the self-reversing case. Check $Q$ and all the sums
\eqref{eq:obs} in each emitted class.
\end{enumerate}
A return passing step 2 has least period $n$, since the numerator
is strictly minimal at the start. A shorter bit period would imply
a shorter state period by uniqueness. Conversely every required
class is produced from its chosen generator by
Proposition~\ref{pr:least}. The tie rule eliminates duplicates
without storing previous outputs. The condition on $Q_0$ is
invariant under reversal by \eqref{eq:rev}. We do not assume
this for the individual tags.

There are $O(n2^{n/2})$ trial divisions. The first sum in
\eqref{eq:least}, with $T_0=1$, bounds twice the number of odd
starts examined, even before the coprimality test. Its second
bound and \eqref{eq:mat} give $2^{n/2+o(n)}$ over all weights.
During the simulation $a_i+q$ grows by a factor at most $3/2$
per step. Its initial bit length is $O(n)$, and all subsequent
states, unreduced numerators and sums have $O(n)$ bits. All the
work per candidate is polynomial in $n$. Output can be streamed.
This proves the time and space claims.
\end{proof}

\subsection{Comparison with one-direction estimates}
Put $G=D/Q$ and $G^*=D/\qrev$. If $Q_0\le D^{1-\ee}$, then
$G G^*\ge D^\ee$, so at least one exceeds or equals $D^{\ee/2}$.
Reversal preserves the fixed-weight uniform distribution. In the
density range of \cite[Theorem 1]{Hong}, comparison with
$\gcd(D,U_D)$ for a uniform residue $U_D$ gives a vanishing
exceptional fraction. Indeed a union bound over divisors gives
$\tau(D)D^{-\ee/2}$ for the model event in one direction.
For $1/2\le\theta=K/n<\log_3 2$, \cite[Lemma 9]{Hong} bounds
$\Pr(d\mid G)$ by $O(n^3 d^{-\HH(\theta)})$ for $d\mid D$,
where $\HH(x)=-x\log_2 x-(1-x)\log_2(1-x)$. Applying that estimate
in the two orientations bounds our exceptional fraction by
\[
 O\left(n^3\tau(D)D^{-\ee\HH(\theta)/2}\right).
\]
This is a sharper density-dependent estimate in that range.
Equation~\eqref{eq:layer} has no factor $\tau(D)$ and handles
arbitrarily sparse layers. 
The exponent in \eqref{eq:global} also follows by adapting the
deletion argument of \cite[Lemma 9]{Hong}. For clarity, take any
admissible weight and fix $d\mid G$, $d\ge D^{\ee/2}$, in one
orientation. Rotate just after a minimum of the centered partial
sums of $s_i-K/n$, so every suffix has density at most $K/n$.
Delete the last
$\lambda=\max(0,\lfloor\log_2 d\rfloor-\lceil\log_2(n+1)\rceil)$
letters, writing the word as $vu$. Write $F(w)$ for the numerator
polynomial $F_0$ evaluated on any finite word $w$. For $\lambda>0$,
$0\le F(u)\le\lambda 2^{\lambda-1}<d$ since $3^{K/n}<2$.
The weight of $u$ is fixed by $v$, and
\[
 0\equiv 3^{|u|_1}F(v)+2^{|v|}F(u)\pmod d
\]
determines $F(u)$ exactly. Here $|u|_1$ denotes the weight.
At known weight, parity of $F(u)$ recovers the first letter.
Remove its contribution and halve to iterate. The empty suffix
requires no recovery. Counting all $2^{n-\lambda}$ possible $v$
without an entropy estimate, and summing over $d$ and both
orientations, gives \eqref{eq:global} by \eqref{eq:mat}.
This second derivation of the count does not use cycle minima.
The enumeration in Theorem~\ref{th:algorithm} uses only divisors,
integer starting ranges and the recurrence \eqref{eq:step}.

\subsection{A shorter record in the paired case}
A prefix can replace the minimum-state bound in the sign model.
Let $C_{\mathrm{p}}(h,k,T_0)$ count primitive change-set rotation
classes with $L\le T_0$, for $1\le T_0\le A$.
\begin{proposition}\label{pr:prefix}
For odd $1\le k<h$, put
$m=\min(h,\lceil\log_4\sqrt{AT_0}\rceil)$ and $b=\min(k,h-k)$.
Then
\begin{equation}\label{eq:prefix}
 C_{\mathrm{p}}(h,k,T_0)
 \le 2\tau(A)\sum_{j=0}^{\lfloor(m-1)b/h\rfloor}\binom{m-1}{j}.
\end{equation}
Summed over $k$, the count is at most $\tau(A)2^m$, which is
$2^{h/2+o(h)}$ when $T_0=1$.
\end{proposition}
\begin{proof}
Choose the orientation with denominator $q\le\sqrt{AT_0}$ as in
\eqref{eq:m}. If $m<h$, two corresponding solutions of \eqref{eq:x}
with a common prefix of $m$ signs satisfy
\[
 4^m(qx_m-qx'_m)=3^m(qx_0-qx'_0).
\]
Both scaled states at every index are odd integers of absolute
value less than $q$. Thus $2\cdot4^m$ divides $qx_0-qx'_0$ and
$4^m\ge q$ forces equality of the states. The next sign is determined
since the two possibilities $3qx_i\pm q$ differ by $2q$, which is
not a multiple of 4. For $m=h$ the prefix is already the full input.

Mark whichever of changes and nonchanges is less frequent, breaking
a tie in favor of changes. By averaging there is a cut at which
the $m-1$ internal comparisons contain at most $(m-1)b/h$ such marks.
Record these positions, the denominator and the orientation.
The first sign can be made positive by shifting by $h$. This proves
\eqref{eq:prefix}. For the sum over all $k$, record the actual
$m-1$ following signs instead of the minority positions.
\end{proof}

For $T_0=4^{(1-\ee)h}$, $m\le(1-\ee/2)h+O(1)$.
Bounding the binomial sum by $2^{(m-1)\HH(b/h)}$ gives
\[
 \log_2\max(1,C_{\mathrm{p}}(h,k,T_0))
 \le (1-\ee/2)h\HH(k/h)+o(h).
\]
In fact, under the Bernoulli law with parameter $b/h$, each counted
string has probability at least $2^{-(m-1)\HH(b/h)}$. This bound
on the number of classes excludes the cost of finding divisors of $A$.

When $k/h$ stays in a closed subinterval of $(0,1)$ the fraction
of exceptional primitive classes is therefore at most
$2^{-(\ee/2)h\HH(k/h)+o(h)}$. Indeed the number of classes is
$(1-o(1))\binom hk/h$ by the repetition bound in
Section~\ref{sec:counts}, and
$\binom hk\ge2^{h\HH(k/h)}/(h+1)$ by the binomial mode.

\section{A family with two different rates}\label{sec:interleave}

\subsection{Interleaving columns}
Let $t\ge2$ and take pairwise coprime odd integers $a_i\ge3$ for
$0\le i<t$. Choose signs $\sigma_i$, put $P=\prod_i a_i$, and
fix an integer $g\ge1$. Form $t$ columns, each with one exceptional
residue class, then repeat each sign $g$ times. Explicitly, set
\begin{equation}\label{eq:family}
 e_{g(tj+i)+u}=(-1)^j\sigma_i(1-2\ind_{\{a_i\mid j\}}),
 \qquad j\in\Z,\quad 0\le i<t,\quad 0\le u<g .
\end{equation}
Then $e_{\ell+h}=-e_\ell$ for $h=tgP$.

\begin{lemma}\label{le:column}
The paired word is primitive. Its number $k$ of changes modulo $h$
is independent of $g$. Put $a_t=a_0$, $\sigma_t=-\sigma_0$ and let
$b$ count the indices $0\le i<t$ with $\sigma_i\ne\sigma_{i+1}$. Then
\begin{equation}\label{eq:changes}
 |k-bP|\le 2P\sum_{i<t}1/a_i .
\end{equation}
\end{lemma}
\begin{proof}
First take $g=1$. Each column has least period $2a_i$ as a function
of $j$. Indeed a period $v$ would give
$a_i-2=(-1)^v(a_i-2)$ by summing the unalternated values over
$a_i$ rows, so $v$ is even. The exceptional residue then forces
$a_i\mid v$. A shift permuting columns nontrivially would identify
two columns, up to a row shift, with distinct least periods.
Hence a period is a multiple of $t$, and the row shift must be a
multiple of every $2a_i$. This gives least period $2tP$.
After stretching there is at least one change and all changes are
at multiples of $g$. Every period must therefore be divisible by
$g$. Dividing by $g$ proves primitivity and preserves the count.

For adjacent columns, exactly one of the two entries is exceptional
in
\[
 c_i=\frac{P}{a_i a_{i+1}}(a_i+a_{i+1}-2)
\]
rows out of $P$, by the Chinese remainder theorem. Across the last
boundary the condition for the first column becomes
$j\equiv-1\bmod a_0$, giving the same formula. Count changes at the
right endpoints of these comparisons, using periodicity of the
change set. The contribution is $c_i$ if the two baseline signs
agree and $P-c_i$ otherwise. Now sum $c_i\le P/a_i+P/a_{i+1}$.
\end{proof}

\subsection{The denominator of the interleaving}
In this section write
\[
 D_m=4^{tgm}+3^{tgm},\qquad H=D_1,\qquad
 f_i=D_{a_i}/H,\qquad B_0=H\prod_{i<t}f_i .
\]
Thus $A=D_P$. Each $D_{a_i}$ divides $A$, since $P/a_i$ is odd.
For $i\ne j$, $\gcd(D_{a_i},D_{a_j})=H$. Indeed, modulo this
gcd the unit $-r^{tg}$ raised to either $a_i$ or $a_j$ is one,
hence it equals one. Conversely $H$ divides both integers.
The $f_i$ are pairwise coprime, so $B_0=\lcm_i D_{a_i}\mid A$.

\begin{proposition}\label{pr:bounds}
Both $Q$ and $\qrev$ divide $B_0$. Moreover
\begin{equation}\label{eq:loss}
 \prod_{i<t}\frac{f_i}{\gcd(f_i,(P/a_i)^2)}\ \biggm|\ L ,
 \qquad
 1<\frac{\prod_{i<t} f_i}{P^{2(t-1)}}\le L\le B_0<4^{tg\sum_i a_i}.
\end{equation}
\end{proposition}
\begin{proof}
Decompose the sequence in \eqref{eq:family} into $t$ summands, each
supported on one stretched column. The $i$th summand reverses sign
after $tga_i$ places. By uniqueness, the same holds for the periodic
solution of \eqref{eq:x} with this forcing. Iteration for $tga_i$
steps shows that its denominator divides $D_{a_i}$. Adding the
solutions gives $Q\mid B_0$. Reading in reverse order and negating
preserves the sign-reversing shifts, so $\qrev\mid B_0$ as well.

For $x=r$ or $r^{-1}$ put $X=x^g$, $Y=-X^t$ and
$S_g(x)=\sum_{u<g}x^u$. Then
\begin{equation}\label{eq:poly}
 E(x)=S_g(x)\sum_{\ell<t}\sigma_\ell X^\ell
          \sum_{j<P}Y^j(1-2\ind_{\{a_\ell\mid j\}}).
\end{equation}
Modulo $f_i$ we have $Y^{a_i}=1$ and
$\sum_{j<a_i}Y^j=0$. The latter sum as a rational number equals
$f_i/4^{tg(a_i-1)}$ or $f_i/3^{tg(a_i-1)}$, respectively.
This avoids division by $1-Y$ in the residue ring. If $X=1$
modulo a prime divisor of $f_i$, the odd sum at $Y=-1$ would be
one. Thus $1-X$ is a unit, as is its factor $S_g(x)$.

The constant parts of the inner sums vanish modulo $f_i$. For
$\ell\ne i$ the multiples of $a_\ell$ run equally often through all
residues modulo $a_i$, so their contribution vanishes too.
The remaining terms give
\[
 E(x)\equiv-2(P/a_i)\sigma_i X^i S_g(x)\pmod{f_i}.
\]
In both directions the factor multiplying $P/a_i$ is a unit.
Apply \eqref{eq:m} first modulo $f_i\mid A$ and then multiply
over the pairwise coprime $f_i$. This proves the divisibility in
\eqref{eq:loss}. The product of the gcds is at most $P^{2(t-1)}$.

Finally,
\[
 \tfrac12\,4^{tg(a_i-1)}< f_i < 4^{tg(a_i-1)}.
\]
Using $a_i\le2^{a_i-1}$, the base-four logarithm of the fraction
in \eqref{eq:loss} is greater than
$(tg-t+1)\sum_i(a_i-1)-t/2>0$. The upper bound follows from
$H<2\cdot4^{tg}$ and $L\mid Q$.
\end{proof}

\begin{example}\label{ex:loss}
Two possible simplifications fail already for $t=2$, $g=1$.
For $(a_0,a_1)=(5,7)$, $H=25$ and $f_0=44305$ share a factor 5.
For $(7,29)$, $f_0=10928737$ is divisible by 29 exactly once,
whereas $29^2\parallel A=4^{406}+3^{406}$. Both evaluations of $E$
vanish modulo 29 by \eqref{eq:poly} and its reduction above.
Consequently $29\nmid L$. The gcd correction in \eqref{eq:loss}
cannot simply be dropped.
\end{example}

\subsection{Displacing one change}
\begin{lemma}\label{le:move}
For any paired word, flip one sign $e_j$ in the first half together
with its opposite in the second. With $L'$ computed over the same
length,
\begin{equation}\label{eq:unit}
 \frac{A}{\lcm(Q,\qrev)}\ \biggm|\ L'.
\end{equation}
If $j\in J$ and $j+1\notin J$ modulo $h$, this operation moves
the change at $j$ to $j+1$ and preserves $k$.
\end{lemma}
\begin{proof}
The divisor on the left is $\gcd(A,E(r),E(r^{-1}))$ by
\eqref{eq:e}. At $x=r,r^{-1}$ the difference $-2e_j x^j$
is a unit modulo $A$. Hence both new evaluations are units at
every prime dividing that gcd. Formula \eqref{eq:m} proves the
claim. Only the two adjacent comparisons are toggled when $h>1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:move}]
Take the $a_i$ to be all odd primes at most $y$, with $y\to\infty$.
The prime number theorem and partial summation give
\[
 t\sim y/\log y,\qquad \log P\sim y,\qquad
 \sum_i a_i\sim y^2/(2\log y).
\]
For the last estimate use $y\pi(y)-\int_2^y\pi(u)\,du-2$ for
the sum of odd primes. Also $\sum_i 1/a_i=o(t)$ by averaging.
Choose an odd $b\le t$ with $b\sim\delta t$. Prescribe any $b$
baseline changes at the $t$ comparisons. The odd parity makes
the last sign $\sigma_t=-\sigma_0$ as required. By
\eqref{eq:changes}, $k\sim\delta tP$, $\log k\sim y$ and
$h\sim gk/\delta$.

The proof of Proposition~\ref{pr:bounds} gives
\[
 tg\sum_i(a_i-1)-t/2-2(t-1)\log_4 P
   <\log_4 L<tg\sum_i a_i .
\]
Relative to the upper bound all losses tend to zero uniformly in
$g\ge1$. In particular,
\begin{equation}\label{eq:mainlog}
 \log_4 L\sim tg\sum_i a_i
   \sim \frac{g y^3}{2(\log y)^2}
   \sim \frac g2\gammak .
\end{equation}
Since $0<k<h$ eventually, there is a change followed by a
nonchange on the circle. Move it as in Lemma~\ref{le:move}.
We have $A/B_0\mid L'$ and
$\log_4 B_0/h<\sum_i a_i/P\to0$. As $L'\mid A$, this gives
$\log_4 L'/h\to1$.

If the new marked set had a proper repetition, its repetition
count would be odd and at least three. The signs would reverse
after $h'\le h/3$ places, hence the new state denominator would
be at most $4^{h'}+3^{h'}$ by \eqref{eq:x}. It is a multiple of
$L'$, an impossibility for large $y$. This proves primitivity.

Set $g=1$ for \eqref{eq:asymp}. For \eqref{eq:slow}, at each
stage fix the columns and $k$ first. Then take $g$ sufficiently
large that $\kappa(tgP)\ge k$ and the lengths strictly increase.
The uniformity in \eqref{eq:mainlog} allows this choice, and
division by $h\sim gk/\delta$ finishes the proof.
\end{proof}

\begin{corollary}\label{cor:local}
For the low-denominator sequence of Theorem~\ref{th:move}, change
any nonempty subset of signs in a window of $w=o(h)$ consecutive
positions modulo $h$, with opposite changes in the other half.
Then $\log_4 L'/h\to1$ and the new words are eventually primitive.
Here $k$ need not be preserved.
\end{corollary}
\begin{proof}
Rotate both words so the window starts at zero. Put
$B=A/\lcm(Q,\qrev)$ and $\Delta(x)=E_{\mathrm{new}}(x)-E(x)$.
As in Lemma~\ref{le:move},
$B/\gcd(B,\Delta(r)\Delta(r^{-1}))$ divides $L'$.
The difference polynomial has degree less than $w$ and coefficients
in $\{0,2,-2\}$. Neither evaluation vanishes, and their stripped
product is less than $4\cdot16^w$ by the proof of
Lemma~\ref{le:window}. Thus $L'> A/(4 B_0\,16^w)$.
The growth and primitivity arguments above apply.
\end{proof}

\section{Finite checks and scope}\label{sec:checks}

The accompanying Python program uses exact integer arithmetic.
Its extended run checks 453,148 admissible labelled words through
$n=18$, including powers. It compares the rotation classes returned
by the search with the classes obtained directly from these words.
It also checks 948,041 instances of the product estimates in
Lemmas~\ref{le:two} and~\ref{le:window}. In the paired model it
tests 32,767 half-period inputs through $h=15$ up to global negation,
and all 2,305 eligible moves through $h=10$ with the same convention.

For $Q_0=1$ the program tries 17,550,444 odd starts before the
coprimality test through $n=36$. Apart from the integral cycle,
it finds three reversal pairs of primitive rotation classes.
Their lengths and unordered pairs of state denominators are
\[
 (11,\{19,95\}),\quad(24,\{259,12545\}),\quad
 (31,\{389,5516425\}).
\]
Direct summation over every shift gives $Q_1=Q$ in each of these
six classes. The verifier keeps a set for comparison on these small
inputs. The separate program \texttt{enumerate.py} implements
the streaming algorithm in Theorem~\ref{th:algorithm} with the
canonical orientation rule. Using \eqref{eq:tight} reduces the
number of odd starts to 5,446,695 and gives the same seven classes,
including the integral control. The first two reversal pairs also
occur in the finite checks of \cite{FC}.

Table~\ref{tab:move} gives examples from \eqref{eq:family} with
$g=1$ and all $\sigma_i=1$. The program computes the total on the
binary word, reduces its denominator, and checks primitivity before
and after the move. The bit length of $d>0$ is
$\lfloor\log_2 d\rfloor+1$.

\begin{table}[ht]
\caption{A move from $j$ to $j+1$, with $j$ indexed from zero.}\label{tab:move}
\centering
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Moduli $a_i$ & $h$ & $k$ & $j$ & Bits of $L$ & Bits of $L'$\\
\midrule
$(3,5)$       & 30 & 15 & 4 & 28 & 58\\
$(3,5,7,11)$  & 4,620 & 1,767 & 8 & 183 & 9,241\\
$(5,7,9,11)$  & 13,860 & 4,973 & 8 & 231 & 27,714\\
\bottomrule
\end{tabular}
\end{table}

No finite search is required by the proofs. The small-denominator
construction always gives $L>1$. The counting bounds allow isolated
exceptions at arbitrarily large lengths. Neither the unrestricted
single-tag question nor the Collatz conjecture is settled here.

\subsection*{Contributions and verification}
MoZiling8 chose the direction of research, formulated the questions
and requested the checks, literature review and English paper.
OpenAI Codex (GPT-6) developed the mathematical arguments and
examples, wrote and ran the programs, searched the literature
and drafted this manuscript. The work was generated primarily
by AI. The same AI system audited the arguments using a separate
implementation. The paper makes no claim of independent human
verification, formal proof checking or peer review.

\end{document}